\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{newpxtext}
\usepackage[english]{babel}
\usepackage[margin=27mm,headheight=15pt,headsep=16pt,footskip=29pt]{geometry}
\usepackage{amsmath,amsthm,mathtools,newpxmath,microtype,enumitem,booktabs,array,tikz-cd}
\usepackage{xcolor}
\usepackage{fancyhdr,xurl}
\usepackage[colorlinks=true,allcolors=teal!70!black,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Integral fibres of quadrics over a computable totally real extension},pdfauthor={Taoyu Zhu}}
\usepackage[font=small,labelfont=bf]{caption}
\definecolor{ink}{HTML}{164E54}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2em,topsep=4pt,itemsep=2pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}

\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}

\allowdisplaybreaks[2]
\title{\bfseries Integral fibres of quadrics over a computable\\totally real extension}
\author{Taoyu Zhu$^{1,2}$\\[4pt]
\small $^{1}$ Biomedical Pioneering Innovation Center (BIOPIC), Peking University\\
\small $^{2}$ Ourproof}
\date{Research draft, 24 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We construct a computable totally real Galois extension
of the rationals with a splitting algorithm. Over its
ring of integers we determine, for every positive integer
parameter, whether each of four equations has a point.
The criterion tests parity at a sparse set of primes.
We keep the local degree odd at these primes and adjoin
integral representations of every sufficiently large
compatible target, allowing all square factors to be
removed before construction.
On a smooth affine quadric in four variables the criterion
also specifies exactly how inverting primes changes the
answer. The ordinary integer coordinates that lift on a
fixed quadric have density exceeding \(0.9998\).
Both the set of coordinates and its density can have
any prescribed computably enumerable Turing degree.
\end{abstract}
\section*{AI Disclosure}
The author proposed studying Diophantine problems in few variables and supplied the earlier manuscripts.
OpenAI's Codex agents developed the arguments, wrote this draft and tested finite examples.
The proofs have not undergone external peer review or formal verification.
\tableofcontents
\clearpage
\section{Introduction}

Consider the equation
\[
      X^2+73Y^2=1169(1+73Z^2+T^2).
\]
The point \((1,4,0,0)\) is visible over the integers.
We construct a single infinite algebraic extension
\(F/\Q\) in which no algorithm can decide, given a
positive integer \(t\), whether \(Z=0,T=t\) extends
to a point. The same inputs work over \(F\) and over
its full ring of integers. Among the first ten thousand inputs only
\(t=7463\) fails,
and the exact limiting proportion of successes
computes the halting problem.

\subsection{Background}

Davis, Putnam and Robinson~\cite{DPR} and
Matiyasevich~\cite{Mat} established undecidability
over the integers with no bound on the number of
variables. Koymans and Pagano~\cite{KP22} treated
infinite rings finitely generated over \(\Z\).
Alp\"oge, Bhargava, Ho and Shnidman~\cite{ABHS52}
proved undecidability for all rings of integers of
number fields using rank stability for abelian varieties.
For few unknowns the domain matters. The preprint
of Sun and Xie~\cite[Theorem 1.1 and Corollary 1.1]{SX}
treats three ordinary integers and one nonnegative
integer, four nonnegative integers and five ordinary
integers. Our field has infinite degree. These results leave
the three- and four-variable problems over the ordinary
integers open.

Miller~\cite{RM19} varied subrings of the rationals
to study Turing degrees of Diophantine problems.
Here the base field can be held fixed, and inverting
a rational prime has an explicit effect on the set
of soluble parameters. We use the Chebotarev density
theorem~\cite{Cheb51} to prescribe complete splitting
together with a single quadratic nonresidue condition.
Gorodetsky's estimate~\cite{Gor52} for primes in
polynomial residue classes allows us to impose the
local conditions while bounding all real conjugates
of one coordinate.

\subsection{Results}

Theorem~\ref{th:all54} gives a criterion for two
smooth quadrics in three and four variables, a
conic and a quartic in four variables. On every
affirmative input the integral points over the indicated
ring are Zariski dense. The criterion holds over every
finite extension of \(F\) once the index of the
coefficient is sufficiently large. A crucial feature
is that the parameter ranges over all positive integers.
Coding just a sequence of primes would give a lower
bound for the decision problem and would say little
about its density.

Corollary~\ref{cor:fixed54} fixes one four-variable
family and varies only a computable set of allowed
denominators. Theorem~\ref{th:density54} fixes the
ring instead and counts the ordinary integer fibres.
If the box has side length \(H\), the error is
\(O_\epsilon(H^\epsilon)\) for one coordinate and
\(O_\epsilon(H^{1+\epsilon})\) for two, with the
coefficient fixed. The limiting densities need not
be computable, since even counting the successful
fibres in a finite box would require deciding
individual inputs.
\section{Integral points with prescribed local degrees}
\label{sec:field54}

We construct a new field \(F\). Its defining condition on a
prime will be temporary when a computation halts. We shall
also keep adjoining integral points for every sufficiently
large integer compatible with the current conditions.
This second step lets us determine the range of an equation
on all positive integers.

\begin{lemma}\label{lem:make54}
Let \(d,m\) be positive integers with \(m>16d\).
Let \(S\) be a finite set of primes \(q\ge5\) not dividing
\(d\). Suppose that \(-d\) is a square modulo each
\(q\in S\) dividing \(m\). For any bound \(b\) there is an
effective construction of a totally real finite Galois
extension \(L/\Q\) with the following properties.
\begin{enumerate}
\item There is a point \((x,y)\in\mathcal O_L^2\) with
\(x^2+dy^2=m\) and \([\Q(y):\Q]>b\).
\item Every \(q\in S\) is unramified of odd local degree.
\item Every nontrivial Galois subextension ramifies at one
of two specified primes \(Q,T>b\).
\end{enumerate}
\end{lemma}
\begin{proof}
Set \(g(Y)=m-dY^2\). Choose distinct odd primes \(Q,T,U,V\)
above \(b\), outside \(S\) and prime to \(md\), with \(m/d\)
a square modulo \(T\). Such \(T\) exist by complete
splitting in \(\Q(\sqrt{md})\)~\cite[Chapter 8]{Cheb51}.
We construct a monic polynomial \(f\) of large even degree
\(n>b\). All its roots will lie in \((-4,4)\).

\paragraph{Leading coefficients and residue classes.}
Over any one of the finitely many residue fields
\(\F_q\) used below we may prescribe the first
\(l=\lfloor n/4\rfloor\) coefficients below the leading
term of a monic irreducible polynomial of degree
\(m=n,n-1\) or \(n-2\), and its invertible residue
modulo a fixed polynomial \(M\) of degree at most two.
Indeed the count for any such choice, by orthogonality
and Gorodetsky~\cite[(3.3) and Lemma 3.1]{Gor52}, is
\[
 \frac{q^m+O(q^{m/2})}{m q^l\varphi(M)}
       +O\left((l+\deg M+1)q^{m/2}/m\right),
\]
where \(\varphi(M)\) counts units and \(\varphi(1)=1\).
This is positive for large \(n\). With a prescribed
monic factor of degree one or two the first \(l\)
coefficients of the complementary factor can be solved
for successively. The only use of a nonconstant \(M\)
will be to prescribe a norm.

Require \(f\) to have the same first \(l\) coefficients
as \(C_n(Y)=2^{n+1}T_n(Y/4)\), where
\(T_n(\cos t)=\cos(nt)\). These polynomials are monic
in positive degrees by the recurrence starting at
\(2,Y\) with successive terms \(YC_k-4C_{k-1}\).

\paragraph{Primes where the local degree must be odd.}
At every \(q\in S\) prescribe
\(f=(Y-a)h\bmod q\), with \(h\) irreducible of degree
\(n-1\). We require \(g\) to take nonzero square values at
all roots in \(\F_{q^{n-1}}\).
If \(q\mid m\), take \(a=1\). The value at every root
is \(-d\) times a nonzero square and there is no other
condition on \(h\). This case permits an arbitrary power
of a prime already reserved for another form to divide
the target.

For \(q\nmid m\) the conic \(X^2+dY^2=m\) over
\(\F_q\) has \(q-\left(\frac{-d}{q}\right)\) points by
the norm map on the split or nonsplit quadratic algebra.
At most two have \(X=0\). Take \(a\) to be the second
coordinate of any of the others. For a root \(\beta\) of
\(h\) the norm of \(g(\beta)\) to the prime field equals
\[
             (-d)^{n-1}h(\alpha_1)h(\alpha_2),
\]
where \(\alpha_1,\alpha_2\) are the zeros of \(g\).
The product of the two values is the norm of
\(h\bmod g\). The norm on the units of this separable
quadratic algebra is onto. Prescribe the residue to
make the displayed norm one. Euler's criterion gives
the required square. In both cases the roots of \(f\)
and the square roots of all radicands lift by Hensel's
lemma in the unramified extension of odd degree \(n-1\).

\paragraph{Ramification and real roots.}
Make \(f\) irreducible modulo \(U\).
At \(V\) use a linear factor and an irreducible factor
of degree \(n-1\). Modulo \(Q\)
prescribe \(Y^2h\), with \(h\) irreducible of degree
\(n-2\), and choose the constant coefficient modulo
\(Q^2\) of valuation one. The lifted quadratic factor
is Eisenstein, and inertia projects to a transposition.
At \(T\) prescribe a simple linear root at one of the
two zeros of \(g\) and make the other factor irreducible
of degree \(n-1\). Choose the constant modulo \(T^2\)
so that the value of \(f\) at the lifted zero of \(g\)
has valuation exactly one. Both derivatives are units
at the common residue. Thus exactly one radicand has
valuation one and the others are units. Inertia
interchanges just one pair of square roots.

All congruences use a fixed modulus \(m_0\) independent
of \(n\), with exponents two at \(Q,T\) and one
elsewhere. Lift by the Chinese remainder theorem
using the monic integral basis \(1,C_1,C_2,\ldots\)
for the correction \(f-C_n\), of degree at most
\(n-l-1\), with coefficients in this basis bounded
by \(m_0\). On \([-4,4]\) the correction is bounded by
\(m_0(1+\sum_{j=1}^{n-l-1}2^{j+1})<2^{n+1}\) for
large \(n\).
 Alternating signs at the \(n+1\) points
\(4\cos(j\pi/n)\) give distinct real roots in \((-4,4)\).
All radicands are totally positive, giving the required
integral points \((\sqrt{g(\theta)},\theta)\).
The field \(L\) obtained by adjoining all these entries
is Galois.

On the roots of \(f\), the reductions at \(U,V\)
give transitivity and an \((n-1)\)-cycle. The action
is doubly transitive, so conjugates of the transposition
from \(Q\) generate \(S_n\). Conjugates of the inertia
interchange from \(T\) give all independent sign
changes. Hence these two inertia groups normally
generate the full group \(\F_2^n\rtimes S_n\), which
proves (iii). Irreducibility gives \([\Q(\theta):\Q]=n\). All choices can be made by search over
increasing even \(n\) and finite residue classes.
\end{proof}

\subsection{One field and a sequence of coefficients}

Fix an effective listing \((W_i)_{i\ge0}\) of the
computably enumerable subsets of \(\mathbb N=\{0,1,\ldots\}\)
with effective padding. Take \(W_0\) many-one complete
with \(0\notin W_0\). Enumerate pairs \((i,e)\) once
by increasing \(i+e\) and then by increasing \(i\).
The pair at stage \(s\) has \(i\le s\).
Take computable nested finite Galois fields
\(C_s\) exhausting a computable algebraic closure of \(\Q\),
starting with \(C_0=\Q(\zeta_{24})\), by adjoining
successive splitting fields. For a number field \(K\) write
\(j(K)\) for the first \(j\) with \(K\subset C_j\).

Start at \(F_{-1}=\Q\). The letters \(d_s,p_s\) denote
distinct rational primes. We also write \(p(i,e)=p_s\)
for the prime assigned to the current pair.
\begin{enumerate}
\item Take \(d_s\equiv1\bmod24\) with \(d_s\equiv1\bmod p_u\)
for every \(u<s\). Require it to exceed \(s\), every earlier
named prime and all primes ramified in \(F_{s-1}C_s\).
Use \(d_0=73\).
\item Require \(p_s>256d_s\), with \(p_s>p_{s-1}^{10}\)
if \(s>0\). Take it unramified in the compositum below
with \(\Q(\sqrt{d_i})\), splitting completely in
\[
       D_{s,i}=F_{s-1}C_i
        \big(\sqrt{d_j}:0\le j\le s,\ j\ne i\big),
\]
and inert in \(\Q(\sqrt{d_i})\).
Use \(p_0=19009\). In particular every \(p_s\)
is \(1\bmod24\).
\item Call an assigned prime \(p(j,e')\) protected
at stage \(s\) if \(e'\) has not yet appeared in \(W_j\)
by this stage. Let \(S_s\) comprise all such primes.
For every \(j\le s\) and \(16d_j<m\le s\)
with no protected prime of row \(j\) dividing \(m\),
apply Lemma~\ref{lem:make54} to \(d_j,m,S_s\).
Adjoin the resulting fields successively, in lexicographic
order, including for pairs treated at earlier stages.
In each application take \(b\) larger than \(s\),
all primes named so far and all primes ramified in
\[
       H C_s(\sqrt{d_0},\ldots,\sqrt{d_s}),
\]
where \(H\) is the current field, initially \(F_{s-1}\).
Let \(F_s\) be the field at the end of the stage.
\end{enumerate}
Use first successful choices in fixed effective searches
where choices remain. Put
\[
       F=\bigcup_s F_s,\qquad
       P_i=\{p(i,e):e\notin W_i\}.
\]

\begin{lemma}\label{lem:tower54}
These instructions define an infinite computable totally
real Galois extension \(F/\Q\). For every number field
\(K\) the field \(E=KF\) has a splitting algorithm.
If \(i\ge j(K)\) and \(p\in P_i\), at every finite
layer \(KF_s\) from the assignment of \(p\) onwards,
\(p\) is unramified of odd local degree and \(-d_i\)
is a nonsquare in every residue field above it.
For every \(i\) and every \(m>16d_i\) divisible by
no member of \(P_i\), the equation \(x^2+d_i y^2=m\)
has solutions in \(\mathcal O_F\) with unbounded
\([\Q(y):\Q]\).
\end{lemma}
\begin{proof}
First check the choice of primes. Each new field \(L\)
of Lemma~\ref{lem:make54} is linearly disjoint from
\(H C_s(\sqrt{d_0},\ldots,\sqrt{d_s})\).
Their intersection is Galois and unramified at both
\(Q,T\), so is trivial by part (iii).
At stage \(i\) the extension \(D_{i,i}\) is unramified
at \(d_i\), whereas \(\Q(\sqrt{d_i})\) ramifies there.
Hence \(\sqrt{d_i}\notin D_{i,i}\).
The disjointness just proved preserves this exclusion
when each \(L\) enters. At the next stage the new
quadratic field \(\Q(\sqrt{d_{s+1}})\) is disjoint even
from \(F_s C_i(\sqrt{d_0},\ldots,\sqrt{d_s})\), by
ramification at \(d_{s+1}\). Thus inductively
\(\sqrt{d_i}\notin D_{s,i}\) for every \(s\ge i\).
It matters here that the field \(C_i\) in \(D_{s,i}\)
stays fixed as \(s\) increases. Chebotarev's theorem
gives the required primes, and complete splitting in
cyclotomic fields gives the choices of \(d_s\).

For every \(p=p(i,e)\) we have
\[
           \left(\frac{-d_j}p\right)=
           \begin{cases}-1&j=i,\\1&j\ne i.\end{cases}
\]
For later \(j\) this follows from \(d_j\equiv1\bmod p\).
Consequently all applications of Lemma~\ref{lem:make54}
are legitimate, even when the target is a multiple
of a protected prime from another row. A prime in
\(P_i\) splits in the preceding field and \(C_i\).
All new local extensions at it are unramified of odd
degree. Their composita still have odd degree by the
least common multiple rule. This proves the local assertion.

For fixed \(i,m\) in the last assertion all prime divisors
of \(m\) that will ever be assigned have been assigned by
stage \(m\), since \(p_s>s\). The finitely many among
them assigned to row \(i\) will all cease to be protected.
Thus \(i,m\) is treated at every sufficiently late stage,
giving unbounded degrees. There are such targets, for
example large powers of two. This proves infinitude.

All finite stages are effective by arithmetic in number
fields and the searches in Lemma~\ref{lem:make54}.
For a finite Galois field \(B\) containing \(K\), choose
\(s\) with \(B\subset C_s\). The same disjointness at
each subsequent application gives
\(B\cap KF=B\cap KF_s\). Taking \(B\) to contain
any given algebraic numbers proves decidability of
membership. Taking it to contain all coefficients
and roots of a polynomial shows that no new monic
factor can arise after this stage. Each such factor
has coefficients in \(B\). This gives the splitting
algorithm, as well as effective field operations using
algebraic number codes.
\end{proof}

\section{Which positive integers give integral points?}
\label{sec:sol54}

Write \(\mathcal O_E\) for all elements of a field \(E\)
integral over \(\Z\). Every finite extension of \(F\) has
the form \(E=KF\) for a number field \(K\), by taking
finitely many generators. For a ring
\(\mathcal O_E\subseteq R\subseteq E\), let
\[
    S(R)=\{p\text{ rational prime}:1/p\in R\},\qquad
    \mathcal V(P)=\{c\in\Z_{>0}:
                  v_p(c)\text{ is even for all }p\in P\}.
\]
For \(d=d_i\) let \(N(X,Y)=X^2+dY^2\).
Consider the following equations, with parameter \(c\)
running over \emph{all} positive rational integers.
\begin{equation}\label{eq:test54}
\begin{aligned}
  B_c\colon\quad & N(X,Y)=c(1+16d),\\
  A_c\colon\quad & N(X,Y)=c(1+dZ^2),\\
  D_c\colon\quad & N(X,Y)=c\,N(Z,ZT-1),\\
  Q_c\colon\quad & N(X,Y)=c(1+16d)(1+dZ^2+cT^2).
\end{aligned}
\end{equation}
The factor in \(B_c\) is fixed once the row is chosen.
Taking \(Z=4\) in the ternary equation gives this binary
equation.

\begin{theorem}\label{th:all54}
For \(i\ge j(K)\) and any \(\mathcal O_E\subseteq R
\subseteq E\), the sets of parameters giving an \(R\)-point are
\[
 \begin{array}{c|c}
 \text{equation}&\text{set of parameters}\\ \hline
 B_c,\ A_c,\ D_c&\mathcal V(P_i)\\
 Q_c&\mathcal V(P_i\setminus S(R)).
 \end{array}
\]
All four varieties are smooth and geometrically integral.
In each affirmative case the \(R\)-points are Zariski
dense. For the first three equations one may take points
in \(\mathcal O_F\). For \(Q_c\) one may take points
in \(\mathcal O_F[1/p:p\in S(R),\ p\mid c]\).
\end{theorem}

\begin{proof}
Fix \(p\in P_i\) and work in a finite layer \(KF_s\)
containing the coordinates in question, after the assignment
of \(p\). At any place above \(p\), write \(v(p)=1\).
By Lemma~\ref{lem:tower54}, for any pair other than \((0,0)\)
we have
\[
       v(N(x,y))=2\min(v(x),v(y)).
\]
Indeed, after dividing out the common power of \(p\),
cancellation would make \(-d\) a square in the residue
field. All three multipliers of \(c\) in \(B_c,A_c,D_c\)
are norms of pairs that cannot be zero simultaneously
in their two coordinates. Hence an odd \(v_p(c)\)
excludes even field points.

If \(p\notin S(R)\), take a maximal ideal of \(R\)
containing \(p\). In a sufficiently late finite layer \(L=KF_s\)
containing the coordinates, the contraction to \(\mathcal O_L\) is a prime above \(p\).
The localisation of \(R\) at the chosen ideal contains
the corresponding discrete valuation ring of \(L\).
It contains no element of \(L\) of negative valuation,
since such an element times an integral power of the
uniformiser and a unit would invert the uniformiser.
Thus all four coordinates of an \(R\)-point are integral
at that place. When \(p\mid c\), the factor
\(1+dZ^2+cT^2\) is a unit there, as is \(1+16d\). This proves the
necessary condition for \(Q_c\).

\paragraph{Integral fibres.}
For the first three equations suppose \(c\in\mathcal V(P_i)\).
Write \(c=u^2 c_0\) by removing all powers of primes
in \(P_i\), so \(p\nmid c_0\) for all \(p\in P_i\).
For integer values of the auxiliary coordinates every
multiplier \(M\) in these equations is positive and
prime to every member of \(P_i\). For \(D_c\) this
uses \(\gcd(Z,ZT-1)=1\). Whenever \(c_0 M>16d\),
Lemma~\ref{lem:tower54} gives infinitely many distinct
integral solutions of \(N(x,y)=c_0 M\) in \(F\).
Take \((X,Y)=u(x,y)\).
For \(B_c\) the inequality always holds. For \(A_c\)
it holds for all sufficiently large \(Z\), and for
\(D_c\) for all sufficiently large \(Z\) uniformly in
the integer \(T\).

\paragraph{Inverting primes on the four-variable quadric.}
Suppose \(c\in\mathcal V(P_i\setminus S(R))\).
Put
\[
  D=\prod_{\substack{p\in P_i\\v_p(c)\text{ odd}}}
                p^{(v_p(c)+1)/2}.
\]
Then \(1/D\in R\). For integers \(z,t\) with
\(\gcd(t,D)=1\) take \(Z=z,\ T=t/D\). The integer
\[
          m=c(1+16d)\big(D^2(1+dz^2)+ct^2\big)
\]
has valuation \(2v_p(c)\) at \(p\mid D\).
At \(p\in P_i\) dividing \(c\) but not \(D\)
it has the even valuation \(v_p(c)\).
Let \(u^2\) be the product of these fixed prime powers
over \(p\in P_i\) dividing \(c\). We need to avoid
the conditions
\begin{equation}\label{eq:avoid54}
        D^2(1+dz^2)+ct^2\equiv0\bmod p,
             \qquad p\in P_i,\quad p\nmid c .
\end{equation}
A positive lower proportion of the integer pairs in
\([1,H]^2\) meet the coprimality condition and avoid all
of~\eqref{eq:avoid54}. Indeed at each such prime there
are at most \(2p\) forbidden pairs of residues by
solving for \(z\) at fixed \(t\). For any fixed cutoff
\(L\) the Chinese remainder theorem gives a limiting
proportion bounded below by
\[
       \frac{\varphi(D)}{D}
       \prod_{p\in P_i}(1-2/p)>0
\]
uniformly in \(L\). Here \(\varphi\) denotes Euler's
totient. Every further offending prime has
\(p\ll_{c,d,D}H^2\) and costs at most \(2H(H/p+1)\)
pairs. There are \(O_{c,d,D}(\log\log(3H))\) candidate
primes by the growth condition. Dividing by \(H^2\),
the limsup of the cost beyond \(L\) is at most
\(2\sum_{p\in P_i,\ p>L}1/p\), which tends to zero.
For all but finitely many of the surviving pairs,
\(m/u^2>16d\). Apply Lemma~\ref{lem:tower54} to this
integer and multiply the resulting two coordinates by
\(u/D\). This gives infinitely many points in the
claimed ring on each such fibre.

\paragraph{Geometry.}
The projective closures of the three quadrics have
diagonal equations of full rank. For \(D_c\) a zero
of the gradient would have \(X=Y=0\) and \(Z(ZT-1)=0\),
impossible on the equation. Over an algebraic closure the
invertible change \(U=X+\sqrt{-d}Y,\ V=X-\sqrt{-d}Y\)
makes each equation \(UV=f\) for a nonzero polynomial
in the remaining variables. This is irreducible by
primitivity and linearity in \(U\). On each of the
fibres used above \(f\ne0\), so infinitely many points
are dense on the fibre. Their bases are Zariski dense,
since a nonzero polynomial in two variables vanishes on
only \(O(H)\) pairs of the indicated grid. On \(U\ne0\)
one can substitute \(V=f/U\). A Laurent polynomial in
\(U\) vanishing on the points has all coefficients zero
on a dense base and thus identically. This proves the
density assertions.
\end{proof}

\section{Computability and densities of integral fibres}
\label{sec:degrees54}

For a set \(W\subseteq\mathbb N\) let \(W^\wedge\)
denote the set of finite lists with every entry in \(W\),
including the empty list. Many-one equivalence means
that a single computable transformation of inputs in
each direction preserves both answers. In particular
\(W^\wedge\) and \(W\) have the same Turing degree,
even when many-one equivalence fails.

\begin{corollary}\label{cor:unit54}
In Theorem~\ref{th:all54} each of the first three
parameter sets is many-one equivalent to \(W_i^\wedge\).
For \(Q_c\) the corresponding set is
\[
       \{e:e\in W_i\ \text{or}\ 1/p(i,e)\in R\}^{\wedge}.
\]
These equivalences hold on all positive integers, even
if membership in \(R\) is undecidable. For every finite
extension \(E/F\), all computably enumerable Turing
degrees occur in each family over \(\mathcal O_E\).
\end{corollary}
\begin{proof}
Factor the input and list the \(e\) whose primes
\(p(i,e)\) have odd exponent. The assignment of primes
is decidable because they increase effectively.
Conversely, multiply the primes for the distinct
entries of the given list. The two reductions follow
from Theorem~\ref{th:all54}. Effective padding gives
arbitrarily large indices for the same set.
\end{proof}

\begin{corollary}\label{cor:fixed54}
One may fix \(F\), \(d=73\) and the equation \(Q_c\).
On varying the ring among computable localisations of
\(\mathcal O_F\) at computable sets of rational primes,
the parameter sets realise every computably enumerable
Turing degree. On the same rings each of \(A_c,B_c,D_c\)
has many-one complete parameter set.
\end{corollary}
\begin{proof}
Specify the initial listing by taking the usual padded
enumeration at indices \(a+1,\ a\ge0\), and
\[
       W_0=\{1+\langle a,e\rangle:e\in W_{a+1}\}
\]
for a computable pairing bijection. This is consistent
with all earlier requirements. For a given \(a\) invert
all primes \(p(0,b)\) except those with
\(b=1+\langle a,e\rangle\), and no other primes.
An unlisted prime cannot become a unit since an
algebraic integer that is rational is an integer.
Membership in this localisation can be decided in
any finite layer containing the proposed element by
checking the primes below its negative valuations.
Such a valuation persists in every further layer,
and a product of suitable powers of the inverted
primes clears all allowed denominators.
Now apply Corollary~\ref{cor:unit54}. In particular one
choice makes \(Q_c\) soluble for every input while
\(A_c\) still has complete parameter set.
\end{proof}

The change of rings here is essential to the four-variable
quadric. It has a rational point for every \(c\).
Take \(Z=0,\ T=(c-1)/(2c)\) and
\((X,Y)=((c+1)/2)(1,4)\).
There is a second way to see all the degrees on the
\emph{same} quadric for a fixed \(i\), by projecting
ordinary integer coordinates instead of varying \(c\).

\begin{theorem}\label{th:density54}
Fix \(i,K,R\) as in Theorem~\ref{th:all54}.
On \(Q_1\) let \(L_1\) be the set of positive integers
\(t\) for which \(Z=0,T=t\) lifts to an \(R\)-point,
and \(L_2\) the set of pairs of positive integers
\(z,t\) for which \(Z=z,T=t\) lifts.
Write \(L_0=\mathcal V(P_i)\). The three sets are
independent of \(R\) and many-one equivalent to
\(W_i^\wedge\). Write \(r_0=r_1=1,\ r_2=2\). For
each \(\epsilon>0\) and \(H\ge2\),
\begin{equation}\label{eq:dens54}
   \#(L_j\cap[1,H]^{r_j})
     =\delta_j H^{r_j}+O_{i,\epsilon}(H^{r_j-1+\epsilon}),
\end{equation}
where
\[
   \delta_0=\prod_{p\in P_i}\frac{p}{p+1},\qquad
   \delta_1=\prod_{p\in P_i}\frac{p-1}{p+1},\qquad
   \delta_2=\prod_{p\in P_i}\frac{p-1}{p}.
\]
Each density, given by approximations of arbitrarily
prescribed precision, has Turing degree \(W_i\).
In particular all three exceed \(0.9998\), even when
their degrees are complete.
\end{theorem}
\begin{proof}
Theorem~\ref{th:all54} applied to \(B_c\) with
\(c=1+t^2\) or \(c=1+dz^2+t^2\) gives the exact
criteria. To encode a nonempty finite list, let \(p_s\)
be its largest assigned prime. For every selected prime
\(p\) require \(v_p(1+t^2)=1\). There is a residue
modulo \(p^2\) with this property since \(p\equiv1\bmod4\)
and only one lift of a simple root still vanishes.
Set \(t\equiv0\bmod p\) for every other assigned
prime through stage \(s\). Use the least positive
representative of this simultaneous specification.
For \(L_2\) take also \(z=\prod_{u\le s}p_u\).
Both coordinates are at most
\(\prod_{u\le s}p_u^2<p_s^3\).
Since \(d_i<p_s\), both targets are smaller than
\(p_s^{10}<p_{s+1}\). Thus no other assigned prime
interferes. For the empty list take each coordinate
one, since the first assigned prime of row \(i\)
exceeds \(256d_i\). This proves the reductions.

\paragraph{Counting.}
For \(j=0,1,2\) write \(f_j=t,1+t^2,1+dz^2+t^2\),
respectively. Let \(\mathcal M\) consist of integers
with all prime factors in \(P_i\), including one.
The indicator of the condition on \(f_j\) is
\[
     \sum_{\substack{m\in\mathcal M\\m\mid f_j}}(-1)^{\Omega(m)},
\]
where \(\Omega\) counts prime factors with multiplicity.
Let \(\rho_j(m)\) denote the proportion of residue
tuples modulo \(m\) on which \(m\mid f_j\). It is
multiplicative and for \(p\in P_i,\ k\ge1\),
\[
  \rho_0(p^k)=p^{-k},\qquad
  \rho_1(p^k)=2p^{-k},\qquad
  \rho_2(p^k)=(1+1/p)p^{-k}.
\]
For the last formula there are \(p+1\) solutions
modulo \(p\) by the nonsplit norm map, all smooth,
and each has \(p\) lifts per level. Moreover for fixed
\(z\), the congruence in \(t\) has at most two solutions
modulo every \(p^k\), since \(1+dz^2\) is a unit at \(p\).

Write \(\omega\) for the number of distinct prime
divisors. For each \(m\in\mathcal M\) the count in
the box with \(m\mid f_j\) is
\[
    \rho_j(m)H^{r_j}
          +O\big(2^{\omega(m)}H^{r_j-1}\big).
\]
In two dimensions, count \(t\) first for each \(z\).
If \(b(z)\le 2^{\omega(m)}\) counts the allowed
residues of \(t\), this gives \(Hb(z)/m+O(b(z))\).
The sum of \(b(z)\) differs from \(H\) times its
period mean by \(O(m2^{\omega(m)})\), proving the claim.

For every \(\eta>0\),
\[
   \sum_{m\in\mathcal M}\frac{2^{\omega(m)}}{m^\eta}
      =\prod_{p\in P_i}\left(1+\frac{2}{p^\eta-1}\right)
      <\infty
\]
by the growth of the assigned primes. Truncate the
divisor sum at \(B=(d+2)H^2\), since \(f_j\le B\).
The accumulated error is \(O_{i,\eta}(H^{r_j-1}B^\eta)\).
In the main term we may extend the series to infinity
at cost \(O_{i,\eta}(H^{r_j}B^{-1+\eta})\), using
\(\rho_j(m)\le2^{\omega(m)}/m\) and \(0<\eta<1\).
Taking \(2\eta<\epsilon\) proves~\eqref{eq:dens54}
after summing the alternating geometric series at
each prime. The implied constants can use all assigned
primes in place of \(P_i\).

\paragraph{Recovering the answers.}
The loss from any factor at \(p\) is between
\(1/(p+1)\) and \(2/p\). The total loss after
stage \(s\) is bounded by
\(\sum_{u>s}2/p_u<4/p_s^{10}\). Together with
\(p_0=19009\) this proves the numerical bound and
provides effective error control given a \(W_i\)
oracle. Conversely divide a density by the previously
determined factors through stage \(s-1\).
At a stage of row \(i\) the quotient is at most
\(1-1/(p_s+1)\) if \(p_s\in P_i\), and at least
\(1-4/p_s^{10}\) otherwise. These disjoint ranges
can be separated using a finite precision approximation.
Proceeding up to the stage of \((i,e)\) decides
\(e\in W_i\).
\end{proof}

\begin{example}\label{ex:first54}
In row zero \(d=73\) and \(19009\in P_0\).
The single computation
\[
  1+7463^2=2930\cdot19009
\]
gives an excluded fibre at \(t=7463\).
This is the only exclusion for \(1\le t\le10000\).
The other root modulo \(19009\) is \(11546\), and
the next assigned prime exceeds \(1+10000^2\).
Taking \(z=19009\) as well changes the quotient to
\(1390587\), still prime to \(19009\). Thus neither
choice lifts even over \(F\). In contrast, the first
positive argument \(t=1\) lifts with infinitely many
integral points, since \(2\) has no marked prime factor.
\end{example}

\clearpage
\section*{Reproducing the example}
Run \path{python3 -B checks/check_norm54.py} with assertions
enabled and compare \path{checks/norm54.json} apart from
the Python version. The script checks the first assigned
prime, the example, the exceptional input among the first
ten thousand, and the local counts and denominator
calculations on finite cases. It does not construct the
infinite field or certify the asymptotic statements.

\section*{Acknowledgements}
The author thanks the contributors to the Goldbach Open Conjecture Platform
and the Zhihu AI4S Community. On a personal note, the author is grateful
to Sowon, Yerin, Eunha, Yuju, SinB and Umji of GFRIEND for eleven years
of companionship through their music.
\end{document}